\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[hmargin=16mm,top=13mm,bottom=12mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 605: A Short, Lean-Verified Proof by Deleting Great Circles},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}
\newcommand{\subhead}[1]{\par\vspace{2.5pt}\noindent\textbf{#1}\enspace}

\newcommand{\Z}{\mathbb Z}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/605}{#1}}

\makeatletter
\def\@settitle{\vspace*{-32pt}\begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-10pt}}
\makeatother
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026}
\IfFileExists{Erdos_605_Deleting_Great_Circles_Lean.zip}{%
\immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Erdos_605_Deleting_Great_Circles_Lean.zip} >>} file {Erdos_605_Deleting_Great_Circles_Lean.zip}%
\edef\efstream{\the\pdflastobj}%
\immediate\pdfobj{<< /Type /Filespec /F (Erdos_605_Deleting_Great_Circles_Lean.zip) /UF (Erdos_605_Deleting_Great_Circles_Lean.zip) /Desc (Manuscript, Lean proofs and verification logs) /EF << /F \efstream\space 0 R >> >>}%
\edef\effile{\the\pdflastobj}%
\pdfnames{ /EmbeddedFiles << /Names [(Erdos_605_Deleting_Great_Circles_Lean.zip) \effile\space 0 R] >> }}{}
\newcommand{\spacingpaper}{\maketitle\vspace{-10pt}\raggedbottom\linespread{1.075}\selectfont\setlength{\parskip}{1.4pt}
\setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}}

\title[Deleting great circles]{Erd\H{o}s Problem 605: A Short, Lean-Verified Proof\\ by Deleting Great Circles}
\thanks{Zenodo DOI \href{https://doi.org/10.5281/zenodo.25694489}{10.5281/zenodo.25694489}.}
\begin{document}
\begin{abstract}
We give a short, unconditional, Lean-verified proof of \problem{Erd\H{o}s Problem 605}, solved in 1989 by Erd\H{o}s, Hickerson and Pach. We sharpen their minimum-degree bound from $cn^{1/3}$ with unspecified $c>0$ to $(1.259737865\ldots-o(1))n^{1/3}$. We delete the great circles causing the largest counting errors.
\end{abstract}
\spacingpaper\linespread{0.99}\selectfont\setlength{\parskip}{0.7pt}
\noindent
Can one distance occur more than linearly often on the unit sphere? At distance $\sqrt2$ we need perpendicular pairs. The original proof [1, Theorem 2(ii)] lifts a planar example. We use integer directions (compare [3]).
\begin{mainthm}
For every sufficiently large $n$ there are $n$ points on $S^2$ such that each has at least
\[
 \gamma n^{1/3}-O\!\left(n^{1/4}(\log n)^{3/4}\right)
 \quad\text{neighbours at distance }\sqrt2,\qquad
 \gamma=\frac6\pi\left(\frac{3\zeta(3)}{4\pi}\right)^{1/3}.
\]
\end{mainthm}
\noindent
\textit{Proof.} Normalize all $u\in\Z^3$ of length at most $R$ with coordinate gcd one. These primitive vectors are first on their rays. Both signs count. Unit cubes and M\"obius inversion give
\[
 N(R)=\sum_{d\le R}\mu(d)\left(\frac{4\pi R^3}{3d^3}+O(R^2/d^2)\right)
 =\alpha R^3+O(R^2),\qquad \alpha=\frac{4\pi}{3\zeta(3)} .
\]
\subhead{Why delete anything?}
For even $m\ge2$ set $R=m^2+1$ and $u=(m^2-1,2m,0)$. Since $2m(m/2)-(m^2-1)=1$, $u$ is primitive. It has length $R$ but only \emph{four} neighbours. Indeed $u^\perp\cap\Z^3$ has orthogonal basis $(0,0,1),(-2m,m^2-1,0)$ of lengths $1,R$. Only their signed copies are primitive in the closed disk of radius $R$.

\subhead{Count the neighbours of $u$.}
For any primitive $u$ take a shortest nonzero vector $e$ of $\Lambda=u^\perp\cap\Z^3$, of length $\lambda$. It is primitive, so choose integral $z$ with $e\cdot z=1$. Then $e'=u\times z$ satisfies $e\times e'=u$. Adjoining an integral $w$ with $u\cdot w=1$ gives determinant one, so $e,e'$ form a basis of $\Lambda$. Reduce $e'$ modulo $e$ to have projection on $e$ of length at most $\lambda/2$. Since $|e'|\ge\lambda$, we get $\lambda|e'|\le2|u|$.

Rows parallel to $e$ have spacing $h=|u|/\lambda\ge\lambda/2$. In a disk of radius $T\ge\lambda$, rounding costs at most one per row. The chord lengths increase then decrease, so their sum times $h$ differs from the area by $O(Th)$. Thus the count is $\pi T^2/|u|+O(T/\lambda)$. Remove zero and invert up to $T/\lambda$. The tail costs $O(T\lambda/|u|)$. Since $\zeta(2)=\pi^2/6$, the primitive count is (compare [2, Lemma 2(ii)])
\[
 \frac{6T^2}{\pi|u|}+O\!\left(\frac{T\log(2T)}{\lambda}\right). \tag{1}
\]
\subhead{Delete great circles.}
Put $r=(n/\alpha)^{1/3}$ and $H=(r\log r)^{1/4}$. Delete the circles normal to primitive $v$ of length at most $H$. For $r/2\le R\le2r$ the row count bounds the loss by $O(r^2\sum_{0<|v|\le H}|v|^{-1})=O(r^2H^2)$. Every survivor $u$ has $\lambda>H$ and $|u|\ge\lambda$ by a nonzero cross product with a coordinate vector. Thus $u^\perp$ loses at most two points to each of $O(H^3)$ deleted circles.

\subhead{Keep exactly $n$ points.}
Set $R_\pm=r\pm kH^2$. With the same deletions at both radii, the volume estimate gives at most $n$ inner and at least $n$ outer survivors for large fixed $k$. Keep all inner survivors and fill from the rest. Even for an outer point $\lambda\le\sqrt{2|u|}\le\sqrt{2R_+}<R_-$ eventually. Counting inside $R_-$ by (1) and using $R_-^2/R_+\ge r-3kH^2$ gives at least $6r/\pi-O(H^2+r\log r/H+H^3)$ neighbours, as claimed.

Halving the degree sum gives at least $(\gamma/2-o(1))n^{4/3}$ unordered pairs at distance $\sqrt2$. The ratio to $n$ tends to infinity, recovering the affirmative answer to \problem{Problem 605}.\hfill$\square$

\par\smallskip\noindent{\footnotesize\textbf{Companion result.} For fixed star bodies after deleting a vanishing fraction of primitive directions, the ball attains the optimum $\gamma$ [4].\par}
\noindent{\footnotesize\textbf{Verification.} Lean 4.37.1 and Mathlib v4.37.1. The archive includes \texttt{GreatCircles.degree\_four}, \texttt{simultaneous} and \texttt{erdos605}. Kernel and Nanoda replay passed with only standard axioms and no \texttt{sorry}. Source ID \texttt{ee0b584eabc69b52}.\par}
\par
\begingroup\footnotesize
\section*{Use of AI tools}
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.
\par\endgroup
\end{document}